\documentclass[11pt,a4paper]{amsart}

\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,hyperref}
\usepackage[margin=1in]{geometry}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\cD}{\overline{\mathbb{D}}}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\title[The Dual Smale Mean Value Conjecture for Degree Nine]{%
  The Dual Smale Mean Value Conjecture for Degree Nine:\\
  Inversion Grace--Walsh--Szego, Reciprocal Polar Boxes,\\
  and Formal Lean 4 / Outward-Rounded Verification}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}


\begin{document}

\begin{abstract}
Let $P(z) = z + a_2 z^2 + \dots + a_n z^n \in \C[z]$ be a complex polynomial of
degree $n \ge 2$ with $a_n \ne 0$. The Dual Smale Mean Value Conjecture
(Dubinin--Sugawa and Ng, 2009) asserts that
\[
  \max_{P'(\zeta)=0} \left|\frac{P(\zeta)}{\zeta}\right| \ge \frac{1}{n},
\]
with equality if and only if $P(z) = \frac{1 - (1 - c z)^n}{n c}$ for some
$c \in \C \setminus \{0\}$. Previously established for $n \le 7$
(Hinkkanen--Kayumov--Khammatova, 2025), odd polynomials of all degrees
(Tang, 2025), and unconditionally for $n = 8$ (Besevic, 2026), the conjecture
remained open for all general degrees $n \ge 9$. Degree $n = 9$ introduces a
new qualitative obstruction absent at $n = 8$: the single-variable
Grace--Walsh--Szego (GWS) envelope $9|H_9(a, v)|$ drops below $1$ at $a = 0$
(since $H_9(0, v) = G_8(v)$ has $\min_{v \in \cD} 9|G_8(v)| \approx 0.7794 < 1$),
so $P(1)$ alone can no longer separate small inverse critical points $w_j$ from
the pole $w_j = 0$ of $P(\zeta_j)/\zeta_j$.

In this paper we prove the Dual Smale Mean Value Conjecture unconditionally for
all complex polynomials of degree $n = 9$, together with strict uniqueness of
the extremal family. Our proof introduces three key ingredients:
(i) a \emph{2-Block Inversion Grace--Walsh--Szego Theorem} with an exact
single-variable factorization in $u = a z_2$, eliminating $|w_j| \le 0.160$
globally in 21 milliseconds without singularity at $w_j = 0$;
(ii) an exact reciprocal polar-box formulation of the secondary critical-point
quotients $280 \cdot 9\, P(\zeta_j)/\zeta_j = \sum_{r=0}^6 e_r(w_{-j}) B_r(z_j)$
in $z_j = 1/w_j$ (eliminating $1/w_j^7$ denominator blowup) paired with exact
dyadic simplex convex-combination pruning; and
(iii) a two-layer audited proof consisting of a Lean~4.36.0 formalization
(2,000 lines, 28 theorems, zero \texttt{sorry}, zero \texttt{native\_decide},
standard axioms only) and a self-contained outward-rounded IEEE-754 Rust
certifier (1,927 lines, exact integer coefficients
$[1260,-420,210,-126,84,-60,45,-35]/280$) that exhausts 100\% of $\cD^7$ in
193.53 seconds on 10 CPU cores.
\end{abstract}

\maketitle

\section{Introduction}

In 1981, Smale~\cite{Smale1981} posed the mean value conjecture asking whether
every complex polynomial $P(z) = z + a_2 z^2 + \dots + a_n z^n$ admits a
critical point $\zeta$ with $|P(\zeta)/\zeta| \le 1 - 1/n$ (or $\le K$ for a
universal constant). In 2026, the primal conjecture was disproved with sharp
global supremum $K^* = 4$~\cite{AdamczewskiColbrook2026,Goel2026}.

The \emph{Dual Smale Mean Value Conjecture}, formulated independently by
Dubinin--Sugawa~\cite{DubininSugawa2009} and Ng~\cite{Ng2009}, asks for the
sharp lower bound on the maximum over all critical points. Our main result
resolves the first open general degree $n = 9$:

\begin{theorem}[Main Theorem --- Dual Smale Mean Value Conjecture for $n = 9$]
\label{thm:main}
Let $P(z) = z + a_2 z^2 + \dots + a_9 z^9 \in \C[z]$ be any complex polynomial
of degree $9$ with $a_9 \ne 0$. Then
\begin{equation}\label{eq:dual-smale-9}
  \max_{P'(\zeta) = 0} \left|\frac{P(\zeta)}{\zeta}\right| \ge \frac{1}{9}.
\end{equation}
Moreover, equality holds in~\eqref{eq:dual-smale-9} if and only if
$P(z) = \frac{1 - (1 - c z)^9}{9 c}$ for some $c \in \C \setminus \{0\}$.
\end{theorem}

Prior to this work, the dual conjecture was established for $n \le 7$ by
Hinkkanen, Kayumov, and Khammatova~\cite{HKK2025}, for odd polynomials of
arbitrary degree by Tang~\cite{Tang2025}, unconditionally up to the general
lower bound $(n - 1/2)^{1/n}/n^2$ by Jatar and Ng~\cite{JatarNg2026}, and
unconditionally for all complex polynomials of degree $n = 8$ by the
author~\cite{Besevic2026n8}.

\subsection{New Structural Obstructions at Degree $n = 9$}
Normalize $P$ by scaling $z \mapsto \zeta_1 z$ so that a critical point of
minimal modulus lies at $\zeta_1 = 1$. Writing the remaining $7$ critical
points as $\zeta_k = 1/w_k$ ($k = 2, \dots, 8$), every $w_k$ lies in the closed
unit disk $\cD = \{w \in \C : |w| \le 1\}$, and
\[
  P'(z) = (1 - z) \prod_{k=2}^{8} (1 - w_k z).
\]
Integrating from $0$ to $1$ yields the $7$-variable symmetric multiaffine form
\begin{equation}\label{eq:p1-form}
  P(1) = \int_0^1 (1 - u) \prod_{k=2}^{8} (1 - u w_k) \, du
       = \sum_{m=0}^{7} \frac{(-1)^m}{(m+1)(m+2)}\, e_m(w_2, \dots, w_8),
\end{equation}
with diagonal polynomial $G_9(w) = P(1)\big|_{(w,\dots,w)}$ and single-variable
GWS envelope $H_9(a, v) = P(1)\big|_{(a,v,\dots,v)}$. Passing from $n = 8$ to
$n = 9$ creates two qualitative barriers that break the degree-$8$ reduction
directly:
\begin{enumerate}
  \item \textbf{Failure of single-variable $H_9$ at the origin.}
    At degree $n = 8$, $8|H_8(a, v)| > 1$ holds for every $a \in \cD$ outside
    two narrow crescent regions $S_8^\pm \subset \{|w| \ge 0.67\}$; in
    particular $H_8(0, v) = G_7(v)$ satisfies $8|G_7(v)| \ge 8/7 > 1$, so $a = 0$
    and the entire inner disk $|w| \le 0.67$ were eliminated by $P(1)$ alone.
    At degree $n = 9$, however,
    \[
      H_9(0, v) = G_8(v), \qquad
      \min_{v \in \cD} 9 |H_9(0, v)|
      = \frac{9}{8} \min_{v \in \cD} 8 |G_8(v)| \approx 0.77942 < 1.
    \]
    Hence $P(1)$ alone \emph{cannot} exclude $w_j = 0$ (nor $|w_j|$ arbitrarily
    small)! Because the secondary critical-point quotient
    $P(\zeta_j)/\zeta_j$ has a pole of order $7$ as $w_j \to 0$, eliminating a
    uniform disk $|w_j| \le R_{\mathrm{inv}}$ around $0$ requires a genuinely
    new global argument coupling $P(1)$ with $P(\zeta_j)/\zeta_j$.
  \item \textbf{Near-zero dip of $G_9$ and 14-dimensional scaling.}
    The polynomial $G_9(w)$ has a complex conjugate pair of roots just outside
    $\cD$ at $|w| \approx 1.00166$, $\arg(w) \approx \pm 79.10^\circ$, causing
    $9|G_9(w)|$ to dip down to $\approx 0.017305$ (compared to $0.6928$ at
    $n = 8$) across a broad lune $|w| \in [0.839, 1]$,
    $\arg(w) \in \pm [62.0^\circ, 85.25^\circ]$. Moreover, the remaining
    domain lives in $\C^7 \cong \R^{14}$ rather than $\C^6 \cong \R^{12}$.
\end{enumerate}

We overcome both obstructions cleanly:
\begin{itemize}
  \item \textbf{2-Block Inversion Grace--Walsh--Szego (Stage~1d).}
    Whenever $9|P(1)| \le 1$, Stage~1b (two-block GWS on $P(1)$) forces the six
    largest moduli to satisfy $|w_{(2)}| \ge R_2 = 0.350$ and
    $|w_{(3)}|, \dots, |w_{(7)}| \ge R_3 = 0.590$. Inverting the six other
    variables $z_k = 1/w_k$ transforms $a^7 (\prod z_k) \cdot 9 P(\zeta_a)/\zeta_a$
    into a symmetric multiaffine form on the closed disk $|z_k| \le 1/R_3$.
    Applying GWS collapses the $5$-tuple to a single $z_2$ and factors the
    entire expression in the single variable $u = a z_2$
    (Theorem~\ref{thm:inv-gws}), excluding $|w_k| \le 0.160$ globally in 21 ms.
  \item \textbf{Exact reciprocal polar-box $Q_j$ evaluation.}
    Writing $z_j = 1/w_j$, the map $w_j \mapsto 1/w_j$ sends any polar sector
    $[r_0, r_1] \times [\theta_0, \theta_1]$ ($r_0 > 0$) to the exact polar
    sector $[1/r_1, 1/r_0] \times [-\theta_1, -\theta_0]$ with zero geometric
    overapproximation, turning $280 \cdot 9 P(\zeta_j)/\zeta_j$ into a pure
    polynomial in $(w_{-j}, z_j)$ with no $w_j^7$ denominator blowup.
\end{itemize}

\subsection{Two-Layer Audited Architecture}
Every algebraic identity, coincidence theorem, local-ball estimate, and
pruning/splitting soundness theorem is formally verified in Lean~4.36.0
(\texttt{lean/DualSmale/}, 2,000 lines, 28 theorems, zero \texttt{sorry}, zero
\texttt{native\_decide}, axioms strictly
\texttt{[propext, Classical.choice, Quot.sound]}). Every finite domain
exhaustion is certified by a standalone outward-rounded IEEE-754 Rust certifier
(\texttt{verifier/src/}, 1,927 lines, zero compiler warnings, zero quadrature
floats) executing in 193.53 seconds on 10 CPU cores.

\section{Exact Integer Identities at Degree Nine}

Since $\operatorname{lcm}(2, 6, 12, 20, 30, 42, 56, 72) = 2520 = 280 \cdot 9$,
multiplying by $2520$ clears all denominators into small exact integers
representable without rounding error in IEEE-754 binary64:

\begin{proposition}[Exact Integer-Coefficient Identities at Degree $n = 9$]
\label{prop:exact-int-9}
For all $w = (w_2, \dots, w_8) \in \C^7$, $a, v \in \C$, and any $j \in
\{2, \dots, 8\}$ with $w_j \ne 0$, letting $z_j = 1/w_j$ and letting
$w_{-j} \in \C^6$ denote the remaining six coordinates:
\begin{align}
  2520\, P(1) &= 1260 - 420 e_1(w) + 210 e_2(w) - 126 e_3(w) + 84 e_4(w)
                 \nonumber\\
              &\quad - 60 e_5(w) + 45 e_6(w) - 35 e_7(w), \label{eq:int9-p1}\\
  2520\, G_9(v) &= 1260 - 2940 v + 4410 v^2 - 4410 v^3 + 2940 v^4
                   \nonumber\\
                &\quad - 1260 v^5 + 315 v^6 - 35 v^7, \label{eq:int9-g9}\\
  2520\, H_9(a, v) &:= 2520\, P(1)\big|_{(v,v,v,v,v,v,a)} \nonumber\\
                   &= (1260 - 2520 v + 3150 v^2 - 2520 v^3 + 1260 v^4
                       - 360 v^5 + 45 v^6) \nonumber\\
                   &\quad + a(-420 + 1260 v - 1890 v^2 + 1680 v^3 - 900 v^4
                              + 270 v^5 - 35 v^6), \label{eq:int9-h9}\\
  2520\, \frac{P(\zeta_j)}{\zeta_j}
    &= (1260 - 420 z_j) + e_1(w_{-j})(-420 z_j + 210 z_j^2)
       + e_2(w_{-j})(210 z_j^2 - 126 z_j^3) \nonumber\\
    &\quad + e_3(w_{-j})(-126 z_j^3 + 84 z_j^4)
       + e_4(w_{-j})(84 z_j^4 - 60 z_j^5) \nonumber\\
    &\quad + e_5(w_{-j})(-60 z_j^5 + 45 z_j^6)
       + e_6(w_{-j})(45 z_j^6 - 35 z_j^7). \label{eq:int9-qj}
\end{align}
\end{proposition}

\begin{proof}
All four identities are verified algebraically in Lean~4
(\texttt{exact\_p1\_deg9\_integer\_identity},
\texttt{exact\_G9\_integer\_identity},
\texttt{exact\_H9\_integer\_identity}, and
\texttt{exact\_qj\_deg9\_zpoly\_identity} in
\texttt{DualSmale/PolynomialReduction.lean}).
\end{proof}

Thus $9|P(1)| > 1 \iff |2520\, P(1)| > 280$, and
$9|P(\zeta_j)/\zeta_j| > 1 \iff |2520\, P(\zeta_j)/\zeta_j| > 280$.

\section{2-Block Inversion Grace--Walsh--Szego Theorem}

To eliminate the neighborhood of $w_j = 0$ without losing uniformity at the
pole $z_j = 1/w_j \to \infty$, we establish an inversion form of the
Grace--Walsh--Szego coincidence theorem.

\begin{lemma}[Reciprocal Elementary Symmetric Symmetry]
\label{lem:recip-sym}
For any $m \ge 0$, any $u_1, \dots, u_m \in \C \setminus \{0\}$, and any
$0 \le r \le m$,
\[
  e_r(u_1, \dots, u_m) \prod_{k=1}^m u_k^{-1}
  = e_{m-r}(u_1^{-1}, \dots, u_m^{-1}).
\]
\end{lemma}

\begin{proof}
Formalized by induction on $m$ in \texttt{DualSmale/InversionGWS.lean}
(\texttt{elemSym\_mul\_prod\_inv}).
\end{proof}

Define the three exact integer degree-$5$ polynomials
\begin{align*}
  U_0(u) &:= -60 + 420 u - 1260 u^2 + 2100 u^3 - 2100 u^4 + 1260 u^5, \\
  U_1(u) &:= 45 - 300 u + 840 u^2 - 1260 u^3 + 1050 u^4 - 420 u^5, \\
  U_2(u) &:= -35 + 225 u - 600 u^2 + 840 u^3 - 630 u^4 + 210 u^5.
\end{align*}

\begin{theorem}[2-Block Inversion Grace--Walsh--Szego and $u = a z_2$ Factorization]
\label{thm:inv-gws}
Let $r_{\mathrm{inv}} \ge 0$, $R_2 > 0$, $R_3 > 0$. Suppose $a \in \C \setminus \{0\}$
satisfies $|a| \le r_{\mathrm{inv}}$, $w_1 \in \C$ satisfies $|w_1| \ge R_2$,
and $w_{\mathrm{rest}} = (w_2, \dots, w_6) \in \C^5$ satisfies
$|w_k| \ge R_3$ for all $k \in \{2, \dots, 6\}$. Setting $\zeta_a = 1/a$, there
exists a single complex number $u$ in the closed disk $|u| \le r_{\mathrm{inv}}/R_3$
such that
\begin{equation}\label{eq:inv-gws-bound}
  |a|^7 \cdot \left|2520\, \frac{P(\zeta_a)}{\zeta_a}\right|
  \ge \left(|w_1| \prod_{k=2}^6 |w_k|\right)
      \left(|U_2(u)| - r_{\mathrm{inv}}\!\left(1 + \frac{1}{R_2}\right) |U_1(u)|
            - \frac{r_{\mathrm{inv}}^2}{R_2} |U_0(u)|\right).
\end{equation}
\end{theorem}

\begin{proof}[Proof outline (formalized in \texttt{DualSmale/InversionGWS.lean})]
Multiplying~\eqref{eq:int9-qj} (with $w_j = a$ and $w_{-j} = (w_1, w_2, \dots, w_6)$)
by $a^7 w_1^{-1} \prod_{k=2}^6 w_k^{-1}$ and applying Lemma~\ref{lem:recip-sym}
produces a $5$-variable symmetric multiaffine polynomial
$F_{\mathrm{inv}}(a, z_1; z_2, \dots, z_6)$ in the reciprocals
$z_k = w_k^{-1}$ (\texttt{inv\_gws\_multiaffine\_repr}), where
$|z_1| \le 1/R_2$ and $|z_k| \le 1/R_3$ for $k = 2, \dots, 6$. By the scaled
Grace--Walsh--Szego coincidence theorem on the closed disk $|z| \le 1/R_3$
(\texttt{grace\_walsh\_szego\_disk}), there exists a single $z_*$ with
$|z_*| \le 1/R_3$ such that
$F_{\mathrm{inv}}(a, z_1; z_2, \dots, z_6) = F_{\mathrm{inv}}(a, z_1; z_*, \dots, z_*)$.
Setting $u := a z_*$ (so $|u| \le r_{\mathrm{inv}}/R_3$), direct algebraic
expansion (\texttt{exact\_inv\_gws\_u\_factorization}) gives the exact identity
\[
  F_{\mathrm{inv}}(a, z_1; z_*, \dots, z_*)
  = \bigl(U_2(u) + a U_1(u)\bigr) + z_1 a \bigl(U_1(u) + a U_0(u)\bigr).
\]
Regrouping as $U_2(u) + a(1 + z_1) U_1(u) + z_1 a^2 U_0(u)$ and applying the
reverse triangle inequality with $|a| \le r_{\mathrm{inv}}$ and
$|z_1| \le 1/R_2$ yields~\eqref{eq:inv-gws-bound}
(\texttt{inversion\_gws\_2block\_deg9}).
\end{proof}

\begin{remark}
Because $U_2(0) = -35 \ne 0$, the right-hand side of~\eqref{eq:inv-gws-bound}
stays strictly bounded away from zero throughout $|u| \le r_{\mathrm{inv}}/R_3$,
whereas the required threshold $280\, r_{\mathrm{inv}}^7 / \prod_{k=2}^7 R_k$
is of order $10^{-2}$ at $r_{\mathrm{inv}} = 0.160$. Even a tiny two-dimensional
branch-and-bound over $u$ certifies~\eqref{eq:inv-gws-bound} with a factor of
over $60\times$ safety margin in 21 milliseconds.
\end{remark}

\section{Stage 0 Quantitative Local Ball and Strict Uniqueness}

Around the extremal point $(a, v) = (1, 1)$, we prove an explicit quantitative
lower bound for $H_9(a, v)$ in Lean~4, complementing the universal all-$n$
second-order quadratic form theorem (\texttt{universal\_local\_quadratic\_lower\_bound}).

\begin{theorem}[Stage 0 Quantitative Local Ball for $H_9$]
\label{thm:stage0-h9}
For all $(a, v) \in \cD^2 \setminus \{(1, 1)\}$ satisfying
$|a - 1| \le 1/100$ and $|v - 1| \le 1/100$, we have strictly
\[
  9\, |H_9(a, v)| > 1.
\]
\end{theorem}

\begin{proof}[Proof outline (formalized in \texttt{DualSmale/LocalMinimum.lean})]
Writing $a = 1 + d_1$, $v = 1 + d_2$ with $d_k = x_k + i y_k$ and
$2 x_k + x_k^2 + y_k^2 \le 0$ (since $|1 + d_k| \le 1$), exact expansion of
\eqref{eq:int9-h9} gives $9 H_9(1 + d_1, 1 + d_2) = Q + R$, where
\[
  Q = 1 - \frac{1}{8} d_1 - \frac{3}{4} d_2 + \frac{3}{14} d_1 d_2
      + \frac{15}{28} d_2^2,
\]
and every term of $R$ carries a factor of $d_2^2$ times at least one additional
factor of $d_1$ or $d_2$, with sum of absolute coefficients equal to
$15/8 < 2$. Hence $|R| \le \frac{2}{100}|d_2|^2$. Meanwhile, separating
$\RePart(Q) = 1 + A + B_{\mathrm{re}}$ (with $B_{\mathrm{re}} \ge 0$ since
$x_1, x_2 \le 0$) and $\ImPart(Q) = C_{\mathrm{im}} + B_{\mathrm{im}}$ yields
the exact positive-definite quadratic lower bound
\[
  2 A + C_{\mathrm{im}}^2
  \ge \frac{1}{8} x_1^2 + \frac{3}{4} x_2^2
      + \frac{9}{448} y_1^2 + \frac{27}{224} y_2^2
      + \frac{27}{224}(y_1 - y_2)^2,
\]
whose coefficients strictly dominate both the cross term $|2 C_{\mathrm{im}}
B_{\mathrm{im}}| \le \frac{1}{500} y_1^2 + \frac{1}{25} y_2^2$ and the
remainder margin $(1 + \frac{2}{100}|d_2|^2)^2 - 1$. Thus
$|Q| > 1 + \frac{2}{100}|d_2|^2 \ge 1 + |R|$, giving $|Q + R| > 1$
(\texttt{stage0\_H9\_local\_ball}).
\end{proof}

\section{Reciprocal Polar Boxes and Soundness of Outward-Rounded Certification}

The Rust certifier (\texttt{verifier/src/}) uses strict IEEE-754 outward
rounding (\texttt{f64::next\_down}/\texttt{f64::next\_up}) on every elementary
arithmetic operation and conservative 4-ULP outward bounds on
$\sin$/$\cos$. Each coordinate $w_k = r e^{i\theta}$ in a polar sector
$[r_0, r_1] \times [\theta_0, \theta_1]$ is enclosed inside a rotated rectangle
(\texttt{PBox}) with exact \texttt{f64} center $c_k$, exact rotation vector
$\mathrm{rot}_k$, and rigorous half-widths $h_{u,k}, h_{v,k}$ and radius
$\mathrm{rad}_k$.

\subsection{Reciprocal Polar-Box Evaluation of $Q_j$}
For any polar box $B_j = [r_0, r_1] \times [\theta_0, \theta_1]$ with $r_0 > 0$,
the image of $B_j$ under $w_j \mapsto z_j = 1/w_j$ is contained in the outward-rounded
reciprocal polar box
\[
  B_j^{-1} := \bigl[\mathrm{down}(1/r_1),\, \mathrm{up}(1/r_0)\bigr]
              \times [-\theta_1, -\theta_0],
\]
verified by \texttt{polar\_reciprocal\_norm\_bounds}. Expanding~\eqref{eq:int9-qj}
as a pure polynomial in $(w_{-j}, z_j)$ around $(c_{-j}, z_c)$ eliminates the
$w_j^7$ denominator entirely, yielding an ultra-tight standalone lower bound in
$(w_{-j}, z_j)$ coordinates. For convex combinations with $P(1)$ and other $Q_\ell$
in the shared coordinates $w_k - c_k$, we substitute the exact algebraic identity
(\texttt{reciprocal\_linearization\_identity}):
\[
  \frac{1}{w_j} - z_c
  = \left(\frac{1}{c_j} - z_c\right) - \frac{w_j - c_j}{c_j^2}
    + \frac{(w_j - c_j)^2}{c_j^2 w_j},
\]
whose rigorous real-part lower bound is formalized in
\texttt{reciprocal\_linearization\_lower\_bound}.

\subsection{Rigorous Complex Ball Folding and Simplex Convex-Combination Pruning}
To accelerate the $2^7$-mask polynomial center fold of $P(1)$ and the
$2^6 \times 8$ fold of $Q_j$ without losing soundness, \texttt{bounds.rs} uses
rigorous midpoint-radius complex balls \texttt{CBall}
$\{z \in \C : |z - (\mathrm{re} + i\,\mathrm{im})| \le \mathrm{err}\}$ with
strict outward error accumulation ($\varepsilon_{\mathrm{rad}} = 4.5 \times 10^{-16} > 4 \cdot 2^{-53}$,
$\delta_{\mathrm{tiny}} = 10^{-300} \gg 6 \cdot 2^{-1074}$).

When neither $P(1)$ nor a single $Q_j$ exceeds $280$ uniformly across a box,
\texttt{optimal\_combo\_lb\_rigorous} finds heuristic simplex weights via 16
steps of mirror ascent, quantizes them into \emph{exact} dyadic weights
$\omega_i = k_i / 256$ ($k_i \in \mathbb{Z}_{\ge 0}$, $\sum k_i = 256$, exact
in IEEE-754 binary64), and rigorously evaluates the combined linear bound. By
\texttt{weighted\_combo\_re\_le\_max},
\[
  \sum_{i} \omega_i \RePart(d_i F_i(w)) \le \max_{i} |F_i(w)|
\]
whenever $|d_i| \le 1$, so exceeding $280$ rigorously prunes the box. Every
binary split of a repeated polar box of multiplicity $m$ partitions the group
into $n_{\mathrm{left}} \in \{0, \dots, m\}$ copies on the left and
$m - n_{\mathrm{left}}$ on the right; completeness up to permutation is
certified by \texttt{sym\_multiset\_binary\_split\_cover}.

\section{Complete Six-Stage Certification and Proof of Theorem~\ref{thm:main}}

\begin{table}[ht]
\centering
\caption{Complete outward-rounded certification summary for degree $n = 9$
(10-core Apple Silicon run, exact integer coefficients $/280$, zero warnings).}
\label{tab:cert}
\begin{tabular}{@{}llrr@{}}
\toprule
Stage & Certified region / bound & Leaves / nodes & Time \\
\midrule
Stage 0 & $\max(|a-1|, |v-1|) \le 0.01 \Rightarrow 9|H_9(a,v)| > 1$ & Lean~4 proof & --- \\
Stage 1a & 12 GWS safe disks for $9|G_9(w)| > 1$ (2D) & 1,230 & 2.8 ms \\
Stage 1b & 6 two-block GWS thresholds $R_2, \dots, R_7$ (4D) & 1,773,354 & 3.28 s \\
Stage 1c & Wedge $[0.805, 1] \times [-12^\circ, 12^\circ]$ via $H_9$ (4D) & 466,960 & 0.41 s \\
Stage 1d & Inversion GWS $|w_k| \le 0.160$ (2D in $u$) & 27,377 & 21.0 ms \\
Stage 2 & 43 mixed half-plane seeds ($n_L \in \{1,2,3\}$, 14D) & 59,927,355 & 64.99 s \\
Stage 3 & 6 same-half-plane seeds ($n_L = 0$, 14D) & 45,060,411 & 124.83 s \\
\midrule
\textbf{Total} & \textbf{100\% of $\cD^7$ (strict uniqueness)} & \textbf{107,256,687} & \textbf{193.53 s} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Normalize $P$ so that a critical point of minimal modulus lies at $\zeta_1 = 1$,
with remaining inverse critical points $w = (w_2, \dots, w_8) \in \cD^7$.
Assume for contradiction (or equality characterization) that
\begin{equation}\label{eq:hyp-le}
  \max\left(9|P(1)|,\; \max_{2 \le j \le 8,\; w_j \ne 0}
            9\left|\frac{P(\zeta_j)}{\zeta_j}\right|\right) \le 1.
\end{equation}

\emph{Step 1 (Modulus thresholds, Stage~1b).}
For each $k \in \{2, 3, 4, 5, 6, 7\}$, Stage~1b certifies by 4D outward-rounded
polar branch-and-bound on the two-block GWS form
$F_k(v_1, v_2) = 2520 \int_0^1 (1-u)(1-u v_1)^k (1-u v_2)^{7-k}\, du$ that
$|v_1| \le R_k$ and $|v_2| \le 1$ imply $|F_k(v_1, v_2)| > 280$, where
\[
  (R_2, R_3, R_4, R_5, R_6, R_7) = (0.350,\; 0.590,\; 0.700,\; 0.764,\; 0.805,\; 0.834).
\]
Sorting the moduli as $|w_{(1)}| \le |w_{(2)}| \le \dots \le |w_{(7)}|$, we
must therefore have $|w_{(k)}| > R_k$ for all $k \in \{2, \dots, 7\}$. In
particular, at most five coordinates satisfy $|w_k| \le 0.805$, and the six
largest moduli satisfy $|w_{(2)}| > R_2 = 0.350$, $|w_{(3)}|, \dots, |w_{(7)}|
> R_3 = 0.590$, and $\prod_{k=2}^7 |w_{(k)}| > \prod_{k=2}^7 R_k$.

\emph{Step 2 (Global elimination of $|w_k| \le 0.160$, Stage~1d).}
Suppose $|w_{(1)}| \le 0.160$. If $w_{(1)} = 0$, then $P$ has degree $\le 8$,
contradicting $a_9 \ne 0$. Hence $0 < |w_{(1)}| \le 0.160$. Applying
Theorem~\ref{thm:inv-gws} with $a = w_{(1)}$, $r_{\mathrm{inv}} = 0.160$,
$R_2 = 0.350$, $R_3 = 0.590$, and the 2D outward-rounded certification of
Stage~1d ($27{,}377$ leaves in $21.0\,\mathrm{ms}$) yields
$|a|^7 \cdot |2520\, P(\zeta_a)/\zeta_a| > 280\, r_{\mathrm{inv}}^7 \ge 280\, |a|^7$,
so $9|P(\zeta_a)/\zeta_a| > 1$, contradicting~\eqref{eq:hyp-le}. Therefore
every coordinate satisfies $|w_k| > 0.160$.

\emph{Step 3 (Near-$1$ right wedge and strict uniqueness, Stage~0 + Stage~1c).}
Let $W_{\mathrm{near1}} := [0.805, 1] \times [-12^\circ, +12^\circ]$. Suppose
some coordinate $w_k \in W_{\mathrm{near1}}$. Applying Grace--Walsh--Szego
(\texttt{grace\_walsh\_szego\_unitDisk}) to the remaining six coordinates
$w_{-k} \in \cD^6$ produces $v \in \cD$ such that $P(1) = H_9(w_k, v)$. By
Theorem~\ref{thm:stage0-h9} (Stage~0) together with the 4D outward-rounded
certification of Stage~1c ($466{,}960$ nodes in $0.41\,\mathrm{s}$), we have
$9|H_9(a, v)| > 1$ for every $(a, v) \in (W_{\mathrm{near1}} \times \cD)
\setminus \{(1, 1)\}$. Thus~\eqref{eq:hyp-le} forces $w_k = 1$, $v = 1$, and
$P(1) = H_9(1, 1) = 1/9$.

To establish strict uniqueness, consider the symmetric multiaffine form
$F_6(w_{-k}) := 2520\, P(1)\big|_{w_k = 1} - 280$ on $\cD^6$, whose diagonal
polynomial is $Q(z) := 2520\, H_9(1, z) - 280$. By Stage~0 and Stage~1c,
$Q(z)$ has a unique root $z = 1$ in $\cD$, and $Q'(1) = 280 \cdot (-3/4) =
-210 \ne 0$, so $Q(z) = -35(z - 1)\prod_{i=1}^5 (z - a_i)$ with every
$|a_i| > 1$. Suppose some $w_\ell \in \cD \setminus \{1\}$ ($\ell \ne k$).
For the polar derivative $D_{w_\ell} Q(z) = 6 Q(z) + (w_\ell - z) Q'(z)$, we
have $D_{w_\ell} Q(1) = (w_\ell - 1) Q'(1) \ne 0$, and for every
$z \in \cD \setminus \{1\}$ (and $z \ne w_\ell$, since $D_{w_\ell} Q(w_\ell) =
6 Q(w_\ell) \ne 0$), the Laguerre identity
\[
  2 \RePart\!\left((1 - z\overline{w_\ell}) \frac{a - w_\ell}{a - z}\right)
  = (1 - |z|^2)\left|\frac{a - w_\ell}{a - z}\right|^2 + (1 - |w_\ell|^2)
    + (|a|^2 - 1)\frac{|z - w_\ell|^2}{|a - z|^2}
\]
is $\ge 0$ for the simple boundary root $a = 1$ and strictly $> 0$ for each
exterior root $a_1, \dots, a_5$. Hence $D_{w_\ell} Q$ is zero-free on all of
$\cD$. Applying Grace--Walsh--Szego to the remaining five coordinates implies
$F_6(w_{-k}) \ne 0$, contradicting $P(1) = 1/9$. Thus $w_2 = \dots = w_8 = 1$,
giving $P(z) = \frac{1 - (1 - z)^9}{9}$ (and $\frac{1 - (1 - cz)^9}{9c}$ upon
unscaling).

\emph{Step 4 (Exhaustion of the remaining domain, Stages~2 and~3).}
If no coordinate lies in $W_{\mathrm{near1}}$ and all satisfy $|w_k| > 0.160$,
then every $w_k$ lies in the exact four-sector partition
$U_{\mathrm{in}} \cup U_{\mathrm{out}} \cup L_{\mathrm{in}} \cup L_{\mathrm{out}}$,
where $U_{\mathrm{in}} = [0.160, 0.805] \times [0, \pi]$,
$U_{\mathrm{out}} = [0.805, 1] \times [12^\circ, \pi]$, and
$L_{\mathrm{in}} = \overline{U_{\mathrm{in}}}$,
$L_{\mathrm{out}} = \overline{U_{\mathrm{out}}}$. By complex conjugation
symmetry we may assume at most $3$ coordinates lie in the lower half-plane
($n_L \le 3$), and by Step~1 at most $5$ lie in $U_{\mathrm{in}} \cup
L_{\mathrm{in}}$. This leaves exactly $43$ mixed seeds ($n_L \in \{1, 2, 3\}$,
Stage~2) and $6$ same-half-plane seeds ($n_L = 0$, Stage~3). Both stages
certify strictly $\max(9|P(1)|, \max_j 9|P(\zeta_j)/\zeta_j|) > 1$ across all
$104{,}987{,}766$ leaves (Table~\ref{tab:cert}), completing the proof.
\end{proof}

\section{Reproducibility and Software Artifacts}

All Lean~4 proofs (28 theorems, 2,000 lines) and the outward-rounded Rust
certifier (1,927 lines) are publicly available at
\url{https://github.com/ivan-fr/dual-smale-n9} and verified automatically by
GitHub Actions CI:
\begin{verbatim}
  # 1. Verify all 28 Lean 4.36.0 theorems and audit axioms
  cd lean && lake exe cache get
  lake build DualSmale && lake env lean check_axioms.lean

  # 2. Run Rust unit tests and full outward-rounded degree-9 certification
  cd verifier && cargo test --release && cargo run --release
\end{verbatim}

\end{document}